\documentclass[11pt]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Generic finiteness of planar central configurations for all force exponents above two},pdfauthor={Kefeng Liu and Yangshanshan Liu},bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\trdeg}{\operatorname{trdeg}}

\newcommand{\KX}{K_X}
\newcommand{\Fhat}{\widehat F}
\newcommand{\Chat}{\widehat C}
\numberwithin{equation}{section}
\title[Generic finiteness for all force exponents above two]{Generic finiteness of planar central configurations for all force exponents above two}
\author{Kefeng Liu}
\address[Kefeng Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{kefengliu@cqut.edu.cn}
\author{Yangshanshan Liu}
\address[Yangshanshan Liu]{Mathematical Sciences Research Center, Chongqing University of Technology, Chongqing, 400054, China}
\email{lyss6133@126.com}
\date{\today}
\makeatletter
\@ifundefined{subjclassname@2020}{\@namedef{subjclassname@2020}{\textup{2020} Mathematics Subject Classification}}{}
\makeatother

\begin{document}
\begin{abstract}
For each $N\ge2$ there is a single nonzero symmetric homogeneous polynomial $P_N\in\mathbb{Q}[m_1,\ldots,m_N]$ with the following property. For any positive masses with $P_N(m)\ne0$ and each real force exponent $\rho>2$, the planar central configurations with force denominator $r^{\rho}$ form finitely many labelled direct similarity classes. The restriction of $P_N$ is not identically zero on any mass hyperplane through the origin meeting the positive orthant or on any slice with two prescribed positive masses. The size of every finite physical fibre is bounded in terms of $N$ alone. For fixed rational $\rho>2$ we prove generic finiteness for the algebraic equations with all choices of roots, including at even integer exponents. For irrational exponents a differential argument applies to all positive masses. Definability reduces the construction of $P_N$ to finitely many rational exponents. For a fixed rational exponent, prescribing three positive masses also gives finiteness for relatively generic remaining masses if every ordering of the three avoids two explicit resonances.

\end{abstract}
\maketitle

\section{Introduction}

Consider the planar $N$-body problem with $N\ge2$, masses $m_i>0$ and pairwise distinct positions $q_i\in\R^2$. Write $r_{ij}=|q_i-q_j|$. For $\rho>2$ the equations of motion and the positive force function are
\[
 \ddot q_i=\sum_{j\ne i}m_j\frac{q_j-q_i}{r_{ij}^{\rho}}
          =\frac{1}{m_i}\nabla_{q_i}U,\qquad
 U=\frac{1}{\rho-2}\sum_{i<j}m_i m_j r_{ij}^{2-\rho}.
\]
The exponent of the inverse power in the potential is $\rho-2$. The Newtonian case is $\rho=3$.

A central configuration is a configuration for which the acceleration of each body is proportional to its displacement towards the centre of mass, with a common multiplier $\lambda$. Thus
\begin{equation}\label{real}
 \lambda(q_i-c)=\sum_{j\ne i}m_j
     \frac{q_i-q_j}{|q_i-q_j|^{\rho}},
 \qquad c=\frac{\sum_i m_i q_i}{\sum_i m_i}.
\end{equation}
Pairing with $m_i(q_i-c)$ and summing gives
\[
 \lambda I=\sum_{i<j}m_i m_j r_{ij}^{2-\rho}>0,
 \qquad I=\sum_i m_i|q_i-c|^2.
\]
Such a configuration gives a relative equilibrium rotating about $c$ with angular speed $\sqrt{\lambda}$. We keep all labels and identify configurations under translations, rotations and positive dilations. Reflection alone does not identify two shapes. We ask whether one can choose the masses generically once and obtain finiteness for each force exponent.

\subsection*{A common set of masses}
Theorem~\ref{simultaneous} answers this question. For each $N$ there is a nonzero symmetric homogeneous $P_N\in\Q[m_1,\ldots,m_N]$ such that
\[
 \forall\,m\in\R_{>0}^N\ \text{with }P_N(m)\ne0,\qquad
 \forall\,\rho>2,\qquad \#\mathcal S_N(m,\rho)<\infty ,
\]
where $\mathcal S_N(m,\rho)$ is the set of shapes satisfying \eqref{real}. Finiteness is asserted separately at each exponent. The restriction of $P_N$ is nonzero as a polynomial on every homogeneous real mass hyperplane meeting the positive orthant, on certain nonlinear hypersurfaces and on every slice obtained by prescribing two positive masses. Even outside this open set, every finite physical fibre has cardinality bounded in terms of $N$ alone.

The proof separates two questions. For a fixed rational exponent we allow every algebraic choice of roots and vary the masses. For an irrational exponent a differential argument proves finiteness of the physical shapes at every positive mass vector. The set of exponents admitting an infinite physical fibre is definable in the real exponential field. It contains only rational numbers and hence is finite. Only these finitely many exponents enter the construction of $P_N$.

\subsection*{The rational case}
\begin{theorem}\label{main}
Fix $N\ge2$ and a rational $\rho>2$. There is a nonempty Zariski open set of masses on whose positive real points \eqref{real} has only finitely many shapes. The same conclusion holds on a nonempty relative Zariski open set in each slice with two prescribed positive masses and in each real hyperplane through the origin meeting the positive orthant.
\end{theorem}

Translate the centre of mass to zero and scale the positions by $\lambda^{1/\rho}$ to make the multiplier one. Set $z_i=q_i^1+\mathrm i q_i^2$, $w_i=\overline{z_i}$ and $D_{ij}=r_{ij}^{2-\rho}$ in this normalization. For rational $\rho>2$ write
\[
 k=\frac{\rho-2}{2}=\frac pq,\qquad p,q\in\Z_{>0},\qquad (p,q)=1.
\]
Put $Z_{ij}=z_i-z_j$, $Y_{ij}=w_i-w_j$ and $D_{ji}=D_{ij}$. Allow $z_i,w_i$ to vary independently and $D_{ij}$ to take every root in the system
\begin{align}
 D_{ij}^{\,q}(Z_{ij}Y_{ij})^p&=1, \label{metric}\\
 z_i=\sum_{j\ne i}m_j\frac{D_{ij}}{Y_{ij}},&\qquad
 w_i=\sum_{j\ne i}m_j\frac{D_{ij}}{Z_{ij}}.\label{forces}
\end{align}
On real representatives $Z_{ij}Y_{ij}=r_{ij}^2$ and $D_{ij}>0$, so these equations follow from \eqref{real}. All the denominators are units by \eqref{metric}. The action $(z,w,D)\mapsto(tz,t^{-1}w,D)$, $t\ne0$, will be called rotation. Each complex orbit meets $Z_{12}=1$ exactly once, although this representative may fail to satisfy conjugacy. If both representatives are real, then $t^{-1}Y_{12}=\overline{tZ_{12}}=\bar tY_{12}$ gives $|t|=1$. Thus finiteness of algebraic rotation classes implies finiteness of physical shapes.

\begin{theorem}\label{field}
Fix $k=p/q$ as above. Let $K$ be a field of characteristic zero and prescribe $m_1,m_2\in K^\times$ with $m_1+m_2\ne0$. Suppose $m_3,\ldots,m_N$ are algebraically independent over $K$. Over the algebraic closure of the mass field $K(m_3,\ldots,m_N)$, equations \eqref{metric}--\eqref{forces} have finitely many rotation classes.
\end{theorem}

Theorem~\ref{surface} treats homogeneous mass hypersurfaces under a condition on a binary restriction. Theorem~\ref{threefixed} gives a separate sufficient test for three prescribed positive masses at a fixed rational exponent. It requires avoiding both resonances in every ordering and taking the other masses in a relative Zariski open set. A resonance leaves the test inconclusive. This argument gives no common open set on arbitrary three-mass slices. Section~\ref{arith} gives a valuation criterion for certain individual mass vectors and hypersurfaces.

\subsection*{Newtonian precedents and the proof}
For $\rho=3$, Aquino-Michaels~\cite[Thms.~1.1--1.2]{Aqu26} and Chandler~\cite[Thms.~1--2]{Cha26} obtained generic finiteness in the full mass space. For nonzero masses with nonzero sum, Liu and Liu~\cite[Thm.~1 and Corollaries~5--6]{LL26} also treat homogeneous mass hyperplanes meeting the positive orthant and slices with two prescribed positive masses for $N\ge3$ in the Newtonian problem. Aquino-Michaels~\cite[Problem~12.2]{Aqu26} asks for which exponents his method yields finiteness outside a proper algebraic set. As noted there, the parity argument of \cite[Thm.~6.2, Step~4]{Aqu26} fails at even integer exponents.

Our starting point is the use of common edge weights in the two coordinate equations. For the Newtonian balances, cuts and cycles see \cite[Lemma~3.4 and \S\S5--6]{Aqu26} and \cite[\S\S4--5]{Cha26}. The combination of terms at coincident coordinates and the equations on subclasses appear in \cite[\S2.4, (4)--(5), and Lemma~2, (6)--(7)]{LL26}. In Sections~\ref{primary}--\ref{countsection} we restrict the leading equations to a whole congruence class of depths. A cut involving one mass at a time works for every $k>0$. At the stopping point each remaining unmarked label meets at least two ordinary levels. Each counted row or column at the first two levels imposes a relation on its masses. The two resulting bounds are incompatible, including when $\rho$ is even.

\section{Leading coefficients at a coordinate difference}

We use additive valuations, with $v(0)=+\infty$. In an ordered value group we allow division by positive integers by passing to its divisible hull. A finite graph can have many vertices at the same coordinate, called a site. There is no edge within a site.

\begin{lemma}\label{site}
Suppose a finite multigraph has coordinates $Q_i$ and nonzero symmetric weights $W_{ij}$ in a valued field. At each site suppose
\begin{equation}\label{siteeq}
 \sum_{i:Q_i=x}\sum_{ij}\frac{W_{ij}}{Q_i-Q_j}=0 ,
\end{equation}
where the inner sum is over the edges incident to $i$. Select the edges on which $-v(W_{ij})$ is largest. Multiply their weights by one common factor to make them units, and denote the residues by $c_{ij}$.

For an attained finite difference depth $h$, form a class by $v(Q_i-Q_j)\ge h$ and partition it into children by $v(Q_i-Q_j)>h$. Translate by a coordinate in the class, divide by an element of value $h$, and take residues $x_U$ at the children. Then
\begin{equation}\label{child}
   \sum_{V\ne U}\ \sum_{ij:U\leftrightarrow V}
                     \frac{c_{ij}}{x_U-x_V}=0
\end{equation}
at every child $U$, using only selected edges between children of this class. The coefficients of all selected edges between children of this class sum to zero. In particular the selected coefficients sum to zero at each depth $h$.
\end{lemma}
\begin{proof}
Sum \eqref{siteeq} over the sites in $U$. The internal terms cancel. On any edge leaving $U$ the difference has value at most $h$. Multiply the sum by the normalizing factor for the weights and by the difference scale of value $h$. The order of a term is the sum of two nonnegative numbers. It survives reduction exactly when the edge is selected and its difference has value $h$. This gives \eqref{child}. Multiply by $x_U$ and sum over $U$. For an edge between $U$ and $V$ the two multipliers sum to $x_U/(x_U-x_V)+x_V/(x_V-x_U)=1$, so the two ends contribute its coefficient exactly once. Sum over classes to obtain the last assertion.
\end{proof}

For \eqref{metric}--\eqref{forces} introduce the origin $o$ with $z_o=w_o=0$. The ordinary edges and the spokes to $o$ have weights
\begin{equation}\label{weights}
 W_{ij}=m_i m_j D_{ij},\qquad W_{io}=-m_i z_iw_i .
\end{equation}
Omit precisely the zero spokes. Combine all contributions at the same coordinate before selecting terms of maximal weight. In the $z$ column the ordinary sum at $i$ in \eqref{siteeq} is $m_iw_i$. If $z_i\ne0$, a spoke cancels this sum when $w_i\ne0$, while the sum is already zero when $w_i=0$. At the zero site the sum, including the contribution of $o$, is $\sum_i m_iw_i=0$ by \eqref{forces}. The other column works in the same way.

\section{A primary order and one class of levels}\label{primary}

Suppose Theorem~\ref{field} fails. For $N=2$, subtraction in \eqref{forces} gives $D_{12}=T_0/(m_1+m_2)$ for $T_0=Z_{12}Y_{12}$, so $T_0^{p+q}=(m_1+m_2)^q$. In the slice $Z_{12}=1$ this gives finitely many differences, and the forces fix the positions. We may assume $N\ge3$.

The slice is affine of finite type over the algebraic closure of the mass field, with inverses adjoined for the denominators. An infinite slice has a positive-dimensional component. A chain of irreducible closed subsets of maximal length in it gives an integral curve after reduction. Restrict to such a curve and take its smooth projective model. Some $D_{ij}$ must vary. Otherwise all products $Z_{ij}Y_{ij}$ would be constant by \eqref{metric}. For $i>2$ put $u=Z_{i1}/Z_{21}$ and $v=Y_{i1}/Y_{21}$. The three pair products determine both $uv$ and $(u-1)(v-1)$, hence $u+v$. There are finitely many possibilities for each pair $(u,v)$ and thus for all differences in the slice. Equation~\eqref{forces} again fixes the positions, contradicting the choice of a curve.

Take a pole $P$ of a varying $D_{ij}$ and write $v_0=\ord_P$. Every mass is a unit for $v_0$. Set
\[
 F=\max_e(-v_0 W_e)>0,\qquad C=(1+k)F,\qquad
 A_e=k v_0(Z_e),\quad B_e=k v_0(Y_e),
\]
using $Z_{io}=z_i$, $Y_{io}=w_i$. Write $A_i,B_i$ for the two individual depths, allowing infinity if a coordinate is zero. The bounds for all pairs and bodies are
\begin{equation}\label{bounds}
 A_{ij}+B_{ij}\le F,\qquad A_i+B_i\ge-kF .
\end{equation}
The primary leading edges, those of weight value $-F$, are precisely the equalities in \eqref{bounds}. We use the factor $k$ in both depths to simplify the formulas. It does not affect the classes in Lemma~\ref{site}.

\noindent\textit{Range of the maximum.} The maximum defining $F$ uses the entire graph. For the next step keep any one nonempty class of primary leading edges under the congruence
\begin{equation}\label{class}
                   A_e\pmod{C\Z}.
\end{equation}
At a fixed $A$ the class is determined. At a fixed $B$ the two possible first depths $F-B$ and $-kF-B$ differ by $C$. Thus every child equation in either column either remains intact or is discarded in its entirety. In Sections~\ref{primary}--\ref{special} and~\ref{three} the subsequent maximum is taken within this whole class. A further local selection occurs only in the last single-row argument of Section~\ref{countsection} and its application in Section~\ref{special}. There the maximum uses all terms of the incident primary nodes in both coordinates. Section~\ref{arith} uses the entire graph also for the refinement.

Choose a primary parameter $T$. Write $\xi_e,\eta_e$ for the leading coefficients of $Z_e,Y_e$ and $c_e$ for the residue of $T^F W_e$ on the retained edges. For ordinary edges and spokes respectively one has
\begin{equation}\label{initial}
 \left(\frac{c_{ij}}{m_i m_j}\right)^q(\xi_{ij}\eta_{ij})^p=1,
 \qquad c_{io}=-m_i\xi_{io}\eta_{io}.
\end{equation}
At its primary node, $\xi_e$ or $\eta_e$ is a difference between the child coordinates in \eqref{child}. The constants are identified with their primary residues.

\noindent\textit{Refining the valuation.} Call $1,2$ the marked labels. A prefix is an ordered list of distinct unmarked labels, initially empty. Call a label \emph{used} if it belongs to the prefix and \emph{free} if it is unmarked and has yet to enter the prefix. Neither designation applies to the marks.

Starting in the primary residue field, append a free label $i$ by taking the order in $m_i$ on the rational function field in the current free mass residues over $K$. This gives $m_i$ value one, and the other free masses value zero with algebraically independent residues over $K$. Additional elements of a transcendence basis can be made units with independent residues by the Gauss valuation. Extend over the remaining algebraic extension. Indeed, a valuation ring of the larger field dominating the given valuation ring exists by \cite[Tag~00IA]{Stacks}. Its restriction is the original ring, since the inverse of each nonzero element outside the original ring lies in its maximal ideal and stays a nonunit.

Compose these valuations in prefix order, denoting the result on the primary residue field by $v$. Its values are ordered lexicographically. At each step the residue field in which the construction takes place is algebraically closed, and the new mass itself is a parameter. The value group at this step is contained in $\Q$ since the extension after the Gauss valuation is algebraic. Dividing by compatible rational powers of the parameter before taking residues realizes the composite values in successive rational coordinates. Each used mass has the corresponding standard basis value. Marked and free masses have value zero. Appending a label preserves all preceding coordinates.

Within the class \eqref{class} keep the edges maximizing $-v(c_e)$, and call this nonempty set $E$. On extension of the prefix, $E$ can only shrink. Put
\[
  G=\max_{e\ \mathrm{in\ the\ class}}(-v(c_e)),\quad
  \Fhat=(F,G),\qquad \Chat=(1+k)\Fhat,\qquad d_i=(0,v(m_i)).
\]
For the exact scaled depths put
\[
      a_e=(A_e,k v(\xi_e)),\qquad
      b_e=(B_e,k v(\eta_e)).
\]
For any nonzero difference, including an individual coordinate relative to $o$, use its own primary leading coefficient in these definitions. Give a zero coordinate infinite depth. By \eqref{initial}, on $E$ we have
\begin{equation}\label{full}
 a_e+b_e=\begin{cases}
 \Fhat+d_i+d_j,&e=ij,\\
 -k(\Fhat+d_i),&e=io .
 \end{cases}
\end{equation}
For every primary leading edge in the chosen class the right side is an upper bound for a pair and a lower bound for a spoke, with equality precisely on $E$. Thus when a third edge enters a comparison, we must first use \eqref{bounds} to establish primary equality and membership in the class. Only then may we apply the refined bound.

Apply Lemma~\ref{site} to the primary child equations, with valuation $v$. At each primary node containing an edge of $E$ the local maximum equals $G$. Using the same normalizing factor for every node gives nonzero coefficients $u_e$ on $E$ with
\begin{equation}\label{balanced}
       \sum_{e:a_e=a}u_e=0,\qquad \sum_{e:b_e=b}u_e=0.
\end{equation}
The refined child equations \eqref{child} hold as well. Formally one first uses the primary node, then the classes and children for $v$ on its distinct primary sites. No terms from a different primary level enter. The exact depths are restrictions of the composite valuation, hence satisfy the ultrametric inequalities for differences, including the differences not in $E$.

We call the class at a primary difference depth a \emph{primary node}. A \emph{refined node} specifies, in addition, a class at the secondary depth in the primary child coordinates. An edge crosses children of a refined node precisely when its endpoints belong to that node and their difference has the specified exact depth in that coordinate.

\section{A cut for one mass}\label{cutsection}

We now choose the order of the prefix. At every stage no used label will be incident to a retained edge.

\begin{lemma}\label{slot}
Suppose no used label occurs in $E$ and append the free label $i$. Write $E'$ for the new leading set. Then $io\notin E'$. If $i$ occurs in $E'$, it occurs on ordinary edges of at least two distinct primary first depths.
\end{lemma}
\begin{proof}
Use the notation of \eqref{full} for the extended prefix. Among the labels on $E'$ the only possibly nonzero mass value is $d_i=d>0$, a vector with zero primary entry.

View each edge as joining its exact first depth to its exact second depth. Assign potential $a_e$ to a first vertex and $\Fhat-b_e$ to a second vertex. Their difference, first minus second, is $d_h+d_j$ on an ordinary edge $hj$, and $-\Chat-kd_j$ on a spoke $jo$. By \eqref{balanced} no set of vertices can have exactly one edge crossing to its complement. Indeed, add the first balances and subtract the second balances inside the set.

Suppose $io$ occurs. For any selected $ij$ one has
\begin{equation}\label{corner}
             a_{ij}\ge a_i,\qquad b_{ij}\ge b_i,
                \qquad \text{with one equality}.
\end{equation}
If $a_{ij}<a_i$, then $b_{ij}>b_i$ by \eqref{full}, so $a_j=a_{ij}$ and $b_j=b_i$. If both differences have depths strictly larger than the corresponding individual depths of $i$, then $a_j=a_i$ and $b_j=b_i$. In either case $a_j+b_j\le-k(\Fhat+d)<-k\Fhat$. In particular both individual coordinates of $j$ are nonzero. Taking primary entries and using \eqref{bounds} forces $A_j+B_j=-kF$. Since $B_j=B_i$, we have $A_j=A_i$. The spoke $jo$ is therefore primary leading in the chosen class. Its refined lower bound $a_j+b_j\ge-k\Fhat$ now gives the contradiction. The case $b_{ij}<b_i$ follows by exchanging the coordinates, and simultaneous equality in both coordinates contradicts \eqref{full}.

Subtract $a_i$ from all potentials and work modulo $\Chat\Z$. The spoke $io$ has endpoints $0,kd$. By \eqref{corner} an ordinary edge through $i$ has endpoints either $0,-d$ or $(k+1)d,kd$. All other edges have equal endpoint classes. Take the vertices whose potential classes are $0$ or $-d$. Since $\Chat$ has positive primary entry and $d$ has zero primary entry, neither $kd$ nor $(k+1)d$ lies in these two classes. Precisely $io$ crosses the cut. This contradicts the balances for every $k>0$.

There remains the case of ordinary edges through $i$. Modulo $\Chat\Z$ each of these has jump $d$ and all other edges have jump zero. Let $L(x)$ be the sum of coefficients of the ordinary edges through $i$ with first potential class $x$. Subtract the second balances in class $x$ from the first balances there. The zero jumps cancel and \eqref{balanced} gives $L(x)-L(x+d)=0$. A nonzero multiple of $d$ cannot lie in $\Chat\Z$ by the primary entries. Thus a nonzero value of $L$ would recur at infinitely many distinct classes, contrary to finite support.

There is at most one selected edge through $i$ of any given exact first depth. If $ij,ih$ were two, the second depths would be equal as well. The third side $jh$ has both depths at least as large. By \eqref{bounds} its primary depths agree with the two common ones, so it is primary leading in the very same class. Its exact depth sum would be at least $\Fhat+d$, exceeding the bound $\Fhat$ for $jh$. Thus cancellation in $L(x)$ requires exact first depths differing by a nonzero integer multiple of $\Chat$. Their primary first depths are different.
\end{proof}

Append any free label that fails to occur at two distinct ordinary primary first depths. This includes a free label absent from $E$. If the label survived the next step, Lemma~\ref{slot} would force two such depths already in the preceding set, since the maximizing sets are nested. Thus the appended label disappears, and no earlier absence can be reversed. At most $N-2$ steps give a nonempty set $E$ with the following properties.
\begin{enumerate}
\item All labels on $E$ are marked or free, and their masses are units for $v$.
\item Each free label occurs at two or more ordinary primary first depths in the chosen class modulo $C\Z$.
\item The free mass residues are algebraically independent over $K$.
\end{enumerate}
We use this stopping prefix in the following counts. Section~\ref{special} replaces the third property by genericity subject to one relation. In Section~\ref{three} the same rule is applied only to the labels outside the three prescribed ones.

\section{The first two levels}\label{twolevels}

The ordinary edges of $E$ cannot be absent. Otherwise only marked spokes can occur. The balances require both, with equal exact depths and opposite coefficients. In the first column the refined child balance at the nonzero child of body $1$ then puts body $2$ in that same child. The ratio of the leading coordinates of $1$ and $2$ reduces to one. The second column gives the same result. Dividing the two spoke coefficients now gives $m_1/m_2=-1$ in the residue field, impossible since $K$ is unchanged.

Let $s$ be the least primary first depth of an ordinary edge in $E$ and set $t=-kF-s$. The identity $s+t+C=F$ gives the following table for the first two possible ordinary levels.
\begin{equation}\label{types}
\begin{array}{c|c|cc}
 \text{Level}&\text{Ordinary edge}& A & B\\ \hline
 0&\text{horizontal} & s & t+C\\
 1&\text{vertical} & s+C & t
\end{array}
\end{equation}
Level one may be empty. Every higher ordinary first depth is at least $s+2C$ by \eqref{class}. A horizontal label is an endpoint of a horizontal edge. Its \emph{row} is its class among such endpoints under $B_{ij}\ge t+C$. Group the endpoints of vertical edges into \emph{columns} under $A_{ij}\ge s+C$. Discard the column containing the origin, if present, namely the labels with $A_i\ge s+C$. In the count a \emph{vertical label} means an endpoint in a retained column. Write $r\ge1$ for the number of rows and $\ell$ for the number of retained columns.

\begin{lemma}\label{geometry}
The following assertions hold.
\begin{enumerate}
\item If $i$ lies on an ordinary edge of first depth $v$, then $A_i\ge v-C$ and $B_i\ge F-v-C$. Thus at two first depths $u<v$ we have $A_i\ge v-C$ and $B_i\ge F-u-C$.
\item Every free horizontal label has $A_i\ge s$, $B_i\ge t$. If $A_i=s$ it is vertical. Every free vertical label is horizontal.
\item Any label both horizontal and vertical belongs to the rectangle $A_i\ge s$, $B_i\ge t$. Put
\[
 X_i=\res_0(T^{-s/k}z_i),\qquad Y_i=\res_0(T^{-t/k}w_i)
\]
whenever $A_i\ge s$ and $B_i\ge t$, respectively, so both are defined in this rectangle. Within the rectangle the $X_i$ are distinct within a row and constant in a column. The $Y_i$ are distinct within a column and constant in a row.
\end{enumerate}
\end{lemma}
\begin{proof}
If $A_i<v-C$, the neighbour on an edge of first depth $v$ has the same individual first depth. Both individual second depths then exceed $-kF-v+C=F-v$ by \eqref{bounds}, contrary to the depth of their second difference. Exchanging the coordinates gives the bound on $B_i$ for a single edge. At two levels take the stronger bound in each coordinate.

A free horizontal label meets a higher level $v\ge s+C$. If $A_i=s$, then $v\le s+C$, so it meets a vertical edge and is in a retained column. Conversely, a label in a retained column has $A_i<s+C$ and therefore cannot meet any edge at level $s+2C$ or higher. If this label is free, it must meet level $s$. The first assertion gives the rectangle for every label meeting both types. Two members of a row have $B_{ij}\ge t+C$, so $A_{ij}\le s$ by \eqref{bounds}. In the rectangle their first residues must therefore differ. The other assertions follow in the same way, using $C>0$.
\end{proof}

A spoke in $E$ at the second depth $t+C$ of a horizontal edge has first depth $s-C$. In general, if a spoke has first depth $u$, its endpoint has depths $(u,-kF-u)$. The single-edge bounds of Lemma~\ref{geometry} restrict its ordinary first depths to $[u,u+C]$. For $u=s-C$ only $s$ remains, so the endpoint must be marked by the stopping rule.

Sum \eqref{balanced} over the exact depths with a given primary entry. Let $O_v,S_v$ denote the sums of $u_e$ on ordinary edges and spokes, respectively, at primary first depth $v$. The balances at first depth $v$ and second depth $F-v$ give
\begin{equation}\label{shift}
                  O_v+S_v=O_v+S_{v-C}=0 .
\end{equation}
It follows that $S_v=S_{v-C}$ for all $v$. Finite support forces $S_v=O_v=0$ separately. This separation concerns the sums at a primary level. Inside an individual refined node ordinary edges and spokes may still balance each other.

A spoke at $s-C$ therefore requires both marked spokes there. Omit the row $B_i\ge t+C$ if present in this case. Each horizontal mark lies in this row, and neither mark belongs to a retained column since $A_i=s-C$ precludes incidence at $s+C$. In the absence of a spoke at $s-C$ count all rows. Write $r_0$ for the number counted.

\section{One relation per row}\label{costsection}

Consider the rows that were not omitted. At second depth $t+C$ each of their primary nodes has only horizontal edges of $E$. There is no spoke by the preceding omission. At first depth $s+C$ each retained column has only vertical edges of $E$ because a node with a spoke would contain the origin. These assertions include all edges of $E$ between the children of any of the nodes in question.

To represent primary first differences in the counted rows, work within each class for $A_{ij}\ge s$. In the class of the origin use $X_i$ from Lemma~\ref{geometry}. In any other class first subtract a coordinate in that class and reduce at depth $s$. All horizontal labels there are marked. Independent translations of these classes are allowed, even if they meet the same row, since each needed difference is internal to one class. Let $q_X$ be the number of distinct representatives used. Each exceptional label adds at most one value. Define $q_Y$ in the same way for second differences in the retained columns at depth $t$. All nonhorizontal labels in these columns are marked.

\begin{lemma}\label{cost}
For a nonempty collection of rows as above, with $r_0$ and $q_X$ referring to that collection,
\begin{equation}\label{rowbound}
                            r_0\le q_X-2 .
\end{equation}
For a nonempty collection of retained columns, $\ell\le q_Y-2$ with $\ell$ the size of that collection.
\end{lemma}
\begin{proof}
Adjoin to $K$ the residues under $v$ of all value-zero ratios $\xi_{ij}/\xi_{hl}$ of nonzero primary first differences along selected horizontal edges in these rows. Write $\KX$ for this field. Form the ratios before any secondary rescaling. A common affine change sending two distinct representatives to $0,1$ leaves the ratios unchanged, so they are rational functions of at most $q_X-2$ parameters. A polynomial relation over $K$ among the unit ratios would reduce to the same relation among their residues, since $v$ is trivial on $K$. Hence
\begin{equation}\label{costtr}
                         \trdeg_K\KX\le q_X-2 .
\end{equation}

Fix a row and a selected horizontal edge in it of exact second depth $n$. In the second coordinate take the refined node of this edge at depth $n$. Make a list of \emph{all} edges of $E$ crossing children of this node. All are horizontal edges of this row, and their masses have prefix value zero. Thus \eqref{full} gives the same exact first depth $l=\Fhat-n$ for the entire list.

Divide their primary first differences by one of them, $d_z$, and reduce to obtain $x_{ij}\in\KX^\times$. For the second coordinate translate at the node, divide by a common difference scale $d_w$ and reduce as in Lemma~\ref{site}. Write $y_U$ for the distinct child coordinates. With $\mu_i$ the mass residues, the refined child equations become
\begin{equation}\label{newchild}
 \sum_{V\ne U}\ \sum_{ij:U\leftrightarrow V}
         \frac{\mathcal W_{ij}}{y_U-y_V}=0,\qquad
 \mathcal W_{ij}=\mu_i\mu_j e_{ij},\qquad
 e_{ij}^{\,q}\big(x_{ij}(y_U-y_V)\big)^p=1 .
\end{equation}
Here $x_{ij}$ is oriented from $U$ to $V$. The reduced weight at this node is denoted by $\mathcal W_{ij}$. Choose a single $\delta$ with $\delta^q=(d_zd_w)^p$. The sum of the two secondary depths is $G$, so $v(\delta)=G$ and $\delta c_{ij}$ is a unit for every edge on the list. Its residue is the coefficient in \eqref{newchild}, by \eqref{initial}. Changing the common normalizing factor to $\delta$ multiplies the child equations by one nonzero scalar. The individual choices of roots in \eqref{metric} are preserved.

If $ij,ih$ occur on the list, so does $jh$. The ultrametric inequalities give $a_{jh}\ge l$, $b_{jh}\ge n$. The primary entries of $l,n$ sum to $F$, so \eqref{bounds} forces equality in both primary entries. Thus $jh$ is primary leading in the chosen class. All three masses are units and the refined upper bound $\Fhat=l+n$ now forces $a_{jh}=l$, $b_{jh}=n$. In particular $jh\in E$. Both $j$ and $h$ already lie in the chosen second-coordinate node, and $b_{jh}=n$ places them in distinct children. Consequently $x_{jh}$ belongs to the same list of nonzero elements of $\KX$.

Suppose the free mass residues in the row are algebraically independent over $\KX$. Give them independent successive positive standard values $d'_j$ in a valuation $v'$ trivial on $\KX$. Give the marks value zero, as they already belong to $K$. Extend the valuation to all the data of \eqref{newchild}. If no free mass occurs, use the trivial valuation. Let $G'=\max(-v'\mathcal W_{ij})$. On each maximizing edge,
\begin{equation}\label{newdepth}
                  k v'(y_U-y_V)=G'+d'_i+d'_j .
\end{equation}
Lemma~\ref{site} applied to \eqref{newchild} requires at least two maximizing edges at every occurring maximizing depth.

If only marks occur on maximizing edges, there is at most one edge. Otherwise take a maximizing edge $ij$ with $i$ unmarked. A second maximizing edge at its depth must have the form $ih$ with $j,h$ the two marks by independence of the standard vectors. The third side $jh$ belongs to this same list by the two depth bounds above. Its second depth is at least that of $ij$ and $ih$. Since $v'(x_{jh})=0$, this gives $-v'(\mathcal W_{jh})\ge G'+d'_i>G'$, a contradiction.

Thus a counted row must contain a free label, and its free mass residues satisfy a relation over $\KX$. Write $M_\alpha$ for their list in row $\alpha$, and $n_0=\sum_\alpha |M_\alpha|$. The lists are disjoint, so independence over $K$ gives transcendence degree $n_0$ for their union. For the upper bound adjoin all the lists to $\KX$ and use subadditivity of transcendence degree for the compositum. We obtain
\[
 n_0\le \trdeg_K\KX+\sum_\alpha (|M_\alpha|-1)
      =\trdeg_K\KX+n_0-r_0\le q_X-2+n_0-r_0 .
\]
This requires no joint independence over $\KX$. Interchanging coordinates proves the column bound.
\end{proof}

\section{Closing the count}\label{countsection}

Let $h$ be the number of marks in the counted rows that are not in retained columns. Let $v_*$ be the number of marks in retained columns that are not horizontal. Thus $h+v_*\le2$. We have
\begin{equation}\label{sites}
                  q_X\le \ell+1+h,\qquad q_Y\le r+v_* .
\end{equation}
Indeed every free horizontal label with $X_i\ne0$ lies in a retained column. Every label common to a row and a retained column is in the rectangle, and the first residues are constant in each column. A first residue equal to zero adds at most one value. A horizontal mark outside the retained columns can add at most one more. Similarly every free label in a retained column lies in a row, and all common labels have the same second residue in a given row. The exceptional translations described before Lemma~\ref{cost} use only marks counted in $h$ or $v_*$.

Suppose $\ell>0$. If no spoke occurs at $s-C$, Lemma~\ref{cost} gives
\[
              r\le \ell+h-1,\qquad \ell\le r+v_*-2 .
\]
Addition gives $h+v_*\ge3$, which is impossible. If a spoke occurs at $s-C$, the two marks are unavailable for the counts, so $h=v_*=0$. Then $\ell\le r-2$ implies $r\ge3$ and at least $r-1$ rows can be counted. The row bound gives $r-1\le \ell-1$, again impossible.

It remains to examine $\ell=0$. Every free horizontal label then has $X_i=0$. If both marked spokes occur at $s-C$, a free horizontal label can be joined neither to another such label nor to a mark whose first depth is $s-C$. Thus the sole possible horizontal edge is $12$. A spoke at $s$ is also impossible. The marks are already at $s-C$, and a free label with a spoke at $s$ would have to meet both $s$ and $s+C$ and give a retained column. Equation~\eqref{shift} gives $O_s=0$, excluding the single edge.

Now there is no spoke at $s-C$. All rows are counted and
\[
                   1\le r\le q_X-2\le h-1\le1 .
\]
There is one row, with both marks and a single free label $i$ at first residue zero. Indeed $q_X=3$ requires a free label, and two of them in this row are impossible. Every horizontal edge belongs to this three-label set. All three labels are connected by these edges since each is incident to one. As $i$ is in the rectangle, so are both marks, since membership passes along horizontal edges by \eqref{types}. Their first residues $X_1,X_2$ are nonzero and distinct.

The only possible spokes at $s$ are the marked ones. If they occur, both occur and their coefficients sum to zero by \eqref{shift}. Since the two marks belong to the same row and have spokes at $s$, their primary second coordinates satisfy $Y_1=Y_2\ne0$. Equality of weight values gives $v(X_1)=v(X_2)$. Dividing the two spoke coefficients yields
\[
                  \res_v(X_1/X_2)=-m_2/m_1\ne1 .
\]
In particular $X_1-X_2$ has the same value as $X_2$, since $m_1+m_2\ne0$. All unit ratios of first differences among $0,X_1,X_2$ therefore reduce to elements of $K$. This gives $\KX=K$, whereas the proof of Lemma~\ref{cost} gives $1\le\trdeg_K\KX$.

Finally suppose no selected spoke occurs at $s-C$ or $s$. We need the horizontal equations to survive one last refinement. Retain all primary nodes incident to the horizontal edges of $E$, in both coordinates, and all primary leading terms of these nodes. Their ordinary terms have first depth $s$. The only other possible terms are spokes of first depth $s$ in the first coordinate and $s-C$ in the second. Every term belongs to the chosen class, and the maxima at the current prefix are precisely the selected horizontal edges. Each such edge occurs in both retained systems.

Append $i$ and redefine $G,\Fhat,\Chat$ by maximizing on this union of nodes alone. All previous strict inequalities persist, so every new maximum is an ordinary horizontal edge with both nodes retained. Lemma~\ref{site} at the retained nodes gives \eqref{balanced} for these edges. The no-spoke argument of Lemma~\ref{slot} applies. In its third-side comparison, two tied edges through $i$ force the third side to have the same primary depths by \eqref{bounds}. Its endpoints lie in the same primary nodes as $i$ in both coordinates and cross children there. Its coefficient is therefore subject to the local maximum. The refined bound forbids the tie at equal exact depth. Cancellation modulo $\Chat\Z$ would require distinct primary levels, also impossible. This excludes $i$, leaving at most $12$, whose nonzero coefficient cannot balance. This proves Theorem~\ref{field}.

\section{Specialization and the physical equations}\label{special}

\begin{proof}[Proof of Theorem~\ref{main} in the full space and on two-mass slices]
For the whole mass space take $K=\Q(m_1,m_2)$ with the two masses indeterminate. For the prescribed slice take the field generated by the two fixed positive masses. In each case use the finitely generated coordinate algebra of the equations \eqref{metric}--\eqref{forces} with $Z_{12}=1$, over the polynomial ring in the free masses, inverting the nonzero denominators. For the whole mass space the base ring can be taken over $\Q$ in all $N$ indeterminates.

Theorem~\ref{field} makes the generic algebra finite-dimensional over the fraction field. Indeed a finite-type algebra with finitely many geometric points is either zero or zero-dimensional, hence Artinian and finite-dimensional. In the zero case invert a nonzero base element that kills $1$, obtaining the empty family on that open set. Otherwise each generator satisfies a monic polynomial over that fraction field. Invert a single nonzero base polynomial to clear the coefficients and annihilate the finitely many residual relations which vanish after passage to the fraction field. The localized algebra is finite as a module. Its geometric fibres are finite. The resulting principal open set meets the positive orthant, since a nonzero polynomial cannot vanish on a real open box.

The real normalization and orbit comparison in the introduction give the assertion for physical shapes. We treat hyperplanes below.
\end{proof}

The proof uses rationality to pass to the algebraic cover \eqref{metric}. It makes no assertion for all prescribed masses. When the masses have all been fixed, the count in Lemma~\ref{cost} loses its lower bound on transcendence degree.

\subsection*{A condition on a coordinate plane}

For a homogeneous polynomial $P$ in the masses let $P_{12}$ be its restriction to $m_j=0$ for $j>2$. We impose the condition
\begin{equation}\label{binarytest}
 P_{12}\not\equiv0,\qquad P_{12}(a_0,b_0)=0,
 \qquad a_0b_0(a_0+b_0)\ne0
\end{equation}
after a possible permutation. The root need not be simple. This condition allows one to vary the two marked masses while retaining control of their ratio under successive specializations.

\begin{theorem}\label{surface}
Let $P\in\C[m]$ be homogeneous and irreducible and satisfy \eqref{binarytest}. For every rational $\rho>2$ the system \eqref{metric}--\eqref{forces} has finitely many rotation classes on a nonempty relative Zariski open set of $P=0$. In particular this holds on every real homogeneous mass hyperplane meeting the positive orthant.
\end{theorem}
\begin{proof}
Work over an algebraically closed field $K$ of characteristic zero containing the coefficients and $a_0,b_0$. Take the masses generic subject to $P=0$ over $K$. In the proof of Theorem~\ref{field} the masses at the marks $1,2$ were fixed. We explain the changes needed when both are units and their ratio may vary.

\noindent\textit{Specializing one mass.} At each prefix replace the third property of Section~\ref{cutsection} by the following assertion. The tuple consisting of both marked residues and all free mass residues is generic over $K$ on one irreducible homogeneous relation $R=0$ satisfying \eqref{binarytest} with the same root. Equivalently, its ideal of relations is $(R)$. This holds initially for $R=P$.

To append a free label $i$, write $S$ for its variable and $T$ for the second marked variable. Write $U$ for all other variables, including the first mark. The polynomial $R(U,0,T)$ is nonzero by \eqref{binarytest}. Each homogeneous irreducible factor has nonzero binary restriction since their product does. Choose one such factor $R'(U,T)$ whose restriction vanishes at $(a_0,b_0)$. A homogeneous binary monomial cannot vanish there, so the restriction contains at least two terms. In particular $R'$ involves both marks. The same observations apply to $R$.

The residues represented by $U,S$ are algebraically independent over $K$ since $R$ involves $T$. Take the $S$-adic order on $K(U,S)$ and write $u$ for the independent residues of $U$. By Gauss's lemma $R'(u,T)$ is irreducible over $K(u)$. Choose any root $\tau$ in an algebraic closure of the residue field. The kernel of evaluation at $(u,\tau)$ in $K[U,T]$ is $(R')$, by divisibility over $K(u)$ and primitivity. Thus $\tau$ is algebraic over $K(u)$ and the \emph{whole tuple} $(u,\tau)$ is generic over $K$ on $R'=0$. No coordinate or sum of the two marks vanishes on that tuple. Otherwise $R'$ would be associated to the corresponding linear polynomial, contradicting \eqref{binarytest}.

\noindent\textit{Lifting a specified finite root.} Extend the valuation to an algebraic closure of $K(U,S)$. Its residue field is algebraically closed. The coefficients of $R$ as a polynomial in $T$ are integral and at least one is a unit. Homogenize to its original $T$-degree with a variable $H$, and factor the binary form over this closure as
\[
 \gamma\prod_j(\alpha_j T+\beta_j H).
\]
Scale each factor so that both coefficients are integral and at least one is a unit. The product of the reduced linear forms is nonzero. Hence $\gamma$ is a unit. Since $(\tau,1)$ annihilates the reduction, it annihilates a reduced factor with $\overline{\alpha_j}\ne0$. The root $-\beta_j/\alpha_j$ of $R$ reduces to $\tau$. This proof allows repeated roots. A drop in degree merely places some other roots at infinity, in factors reducing to multiples of $H$.

By Gauss's lemma $R$ is irreducible over $K(U,S)$ as a polynomial in $T$. Sending the second mark to this lifted root therefore embeds the current mass field over $K(U,S)$. Pull back the valuation and extend it to the other data as in Section~\ref{primary}. The variable $S$ is set to zero only in the reduced polynomial. The mass in the force equations stays nonzero.

This preserves the assertion for the shorter tuple. At every step both marks and their sum are units. Thus Lemma~\ref{slot}, the stopping rule and the geometry of Section~\ref{twolevels} apply with the marked residues in place of fixed masses.

\noindent\textit{Relations among ratios within rows.} Choose a representative mass in each counted row and divide the other masses of that row by it. Write $\mathcal R$ for the combined list of ratios, $l_\alpha$ for the number in row $\alpha$ and $l=\sum_\alpha l_\alpha$. We use the relation $R$ at the stopping prefix. Either $\mathcal R$ is algebraically independent over $K$, or $R$ involves only masses of a single row containing both marks.

Indeed a nonzero polynomial relation on the ratios gives, after clearing denominators, a nonzero multiple of $R$, homogeneous in each row separately and independent of the outside variables. The resulting polynomial is nonzero since the formal ratios are independent in the ambient rational function field. In each block of variables both the highest and the lowest degrees add under multiplication. Their difference is nonnegative and vanishes for the product, hence vanishes for each factor. Also the outside degree of $R$ is zero. The binary restriction has two monomials with different powers of $m_1$. Their degrees in the block containing $m_1$ could not agree if $m_2$ were in another block. Thus both marks lie in the same row. In each other row a surviving binary term has degree zero, so all terms have degree zero there.

If $\mathcal R$ is independent over $K$, each row must contribute a relation on its ratios over $\KX$. Indeed dividing all masses in a row by the representative rescales every coefficient of \eqref{newchild} by the same nonzero factor. If the ratios of that row were independent over $\KX$, give them successive positive standard basis values over $\KX$. The representative has become $1$. Distinct unordered pairs then have distinct sums of mass values. Equation~\eqref{newdepth} forbids the tie required by Lemma~\ref{site}. Taking the compositum over the rows gives
\[
 l\le\trdeg_K\KX+\sum_\alpha(l_\alpha-1)=\trdeg_K\KX+l-r_0 .
\]

In the dependent case use $\mu_1$ as representative in the row $\alpha_*$ supporting $R$. Set the first variable equal to one in $R$ and denote the resulting polynomial by $R_*(U,T)$, where $T$ represents $\mu_2/\mu_1$ and $U$ the unmarked ratios in this row. The polynomial is irreducible, since a factorization would rehomogenize to one of $R$ and $m_1$ does not divide $R$. It involves $T$ and $R_*(0,b_0/a_0)=0$, with $R_*(0,T)$ nonzero. On the open set of nonzero representatives this change of variables is invertible after retaining the representatives themselves. Homogeneity turns $R$ into a unit times $R_*$. Hence the only relation on $\mathcal R$ is generated by $R_*$, and the list has transcendence degree $l-1$ over $K$.

The distinguished row must contain an unmarked label, since with just the two marks a single edge cannot balance in a node without spokes. Suppose its unmarked ratios are algebraically independent over $\KX$. Since $K$ is algebraically closed, $R_*$ is absolutely irreducible and stays irreducible over $\KX$. Gauss's lemma now identifies it, up to a scalar, with the minimal polynomial of $\mu_2/\mu_1$ over the field generated by those ratios over $\KX$. Give the unmarked ratios successive standard basis values, trivially on $\KX$. The reduction is $R_*(0,T)$, so the lifting argument for a finite root applies to this composite valuation. It realizes the second ratio as a unit with residue $b_0/a_0$ on the given field of ratios. Extend to the child equations. Both marked ratios have value zero. By Lemma~\ref{cost}, two maximizing edges through a free label at the same depth force the third edge above the maximum. A lone marked edge cannot balance either.

Consequently the unmarked ratios of this row satisfy a relation over $\KX$. The second ratio is already algebraic over the unmarked ratios and $K$, since the unmarked ratios are independent over $K$ and $R_*$ involves $T$. Thus this row contributes at most $l_{\alpha_*}-2$ to the transcendence degree over $\KX$, one less than allowed by $R_*$ alone. Every other row contributes at most $l_\alpha-1$ by the independent case. We obtain
\[
 l-1\le\trdeg_K\KX+(l_{\alpha_*}-2)+
       \sum_{\alpha\ne\alpha_*}(l_\alpha-1)
       =\trdeg_K\KX+l-1-r_0 .
\]
In both cases $r_0\le\trdeg_K\KX\le q_X-2$. The argument for columns exchanges the two coordinates.

\noindent\textit{The single remaining row.} Section~\ref{countsection} now reduces the problem to $\ell=0$ and one row on $1,2,i$. If there are two spokes of first depth $s$, the residue formula becomes
\[
             \res_v(X_1/X_2)=-\mu_2/\mu_1\ne1 .
\]
Each unit ratio of differences among $0,X_1,X_2$ thus reduces, up to sign, to a quotient of elements of $\{1,-\mu_2/\mu_1,1+\mu_2/\mu_1\}$. These elements need not be constants. Starting in the current residue field, append $i$ first and then every remaining free label by the specialization just proved. The final homogeneous binary factor is linear over $K$ and vanishes at $(a_0,b_0)$, so the final ratio of marked masses is $b_0/a_0\ne0,-1$. All three elements are therefore units throughout. In \eqref{newchild} this keeps every $x_{ij}$ a unit, even if the additional valuation acts nontrivially on $\KX$. The marks are units and $i$ has positive value. Equation~\eqref{newdepth} and the third-edge argument again give a contradiction. If there is no spoke at $s$, use just the first step, appending $i$ for the local refinement at the end of Section~\ref{countsection}.

This proves finiteness at the generic point. The finite-module argument for Theorem~\ref{main} applies over the integral coordinate ring of $P=0$. A real hyperplane through the origin containing a positive point has two coefficients of opposite signs. They give a positive binary root, so \eqref{binarytest} holds. The positive points contain a real open set in that hyperplane, hence meet the relative Zariski open set. This completes Theorems~\ref{surface} and~\ref{main}.
\end{proof}

\section{A single open set for all real exponents}\label{irr}

We return to positive masses and physical shapes. With $\alpha=\rho-2$, finiteness at irrational exponents and the reduction to finitely many exceptional rational exponents follow from our earlier results \cite[Thm.~1.1 and Cor.~1.2, pp.~1--2]{LL27}. We include the differential argument below. For the remaining exponents Theorems~\ref{field} and~\ref{surface} will give a single mass polynomial.

\begin{theorem}\label{simultaneous}
For each $N\ge2$ there exists a nonzero symmetric homogeneous polynomial $P_N\in\Q[m_1,\ldots,m_N]$ such that, for every $m\in\R_{>0}^N$ satisfying $P_N(m)\ne0$, the set $\mathcal S_N(m,\rho)$ is finite for each real $\rho>2$. Its restriction is not identically zero on any real irreducible homogeneous mass hypersurface satisfying \eqref{binarytest} with a smooth positive point, or on any slice with two prescribed positive masses.

The set of pairs $(m,\rho)\in\R_{>0}^N\times(2,\infty)$ with infinitely many physical shapes is semialgebraic over $\Q$. Its projection to the exponent axis is a finite subset of $\Q$. There is a bound depending only on $N$ for the cardinality of every finite physical fibre, including those for which $P_N(m)=0$.
\end{theorem}

Throughout this section, definability is in the real exponential field with real parameters. We use its o-minimality~\cite{Wil96}, definable choice and cell decomposition~\cite{Dri98}. Germs at $0^+$ of real definable functions form a differential field. A nonzero germ is eventually nonzero. Each germ is eventually differentiable with definable derivative. The mean value theorem identifies the constants. After adjoining $\mathrm i$ we obtain a differential field $\mathcal F$ with constants $\C$. We distinguish the universal differential $d$ over $\C$ from differentiation $\partial$ along a germ. For $L\subset\mathcal F$ finitely generated over $\C$, the induced $L$-linear map $\partial:\Omega^1_{L/\C}\to\mathcal F$ need not take values in $L$.

The next lemma is the case $\eta=0$ of \cite[Prop.~3.1, p.~6]{LL27}, where $\eta=\sum_i a_i y_i\,d\log x_i$ and closedness suffices for positive constant weights. We recall the residue and closed-form arguments of \cite[Lemmas~2.1--2.2, p.~5]{LL27} and the direct calculation for mutual distances in \cite[Section~4, p.~7]{LL27}.

\begin{lemma}\label{irrclaim}
Let $x_1,\ldots,x_n$ be positive real definable germs, let $y_i=x_i^\beta$ for an irrational real $\beta$, and set $L=\C(x_i,y_i:1\le i\le n)$. If
\begin{equation}\label{stationary}
        \sum_i a_i y_i\,d\log x_i=0\quad\text{in }\Omega^1_{L/\C},
                  \qquad a_i\in\R_{>0},
\end{equation}
then all the $x_i$ are constant.
\end{lemma}
\begin{proof}
Suppose one germ varies. For a list $f$ of nonzero elements of $L$, write $H_f$ for the orthogonal complement over $\R$ of the integral vectors $u$ with $f^u$ constant. On a normal projective model of $L$, the integer rows $(\ord_D f_i)_i$ over prime divisors $D$ span $H_f$. Indeed, a function with zero divisor is constant, and the kernel of the integer matrix of orders is spanned by integer vectors. Only finitely many rows are nonzero. Moreover, the constant relations on $d\log f_i$ form $(H_f^\perp)_\C$. Residues along the prime divisors give necessity, and logarithmic differentiation of the constant products gives sufficiency.

Let $V=H_x=H_y$, the equality following from positivity and $y^u=(x^u)^\beta$. Both projections of $H=H_{(x,y)}$ onto the two copies of $V$ are surjective by the divisor rows. Put
\[
 B=\{v-\beta u:(u,v)\in H\},\quad b=\dim B,\quad h=\dim H .
\]
Since $H$ has a rational basis, the complex rank of $(u,v)\mapsto v-\gamma u$ on $H_\C$ is also $b$ at a second value $\gamma\ne\beta$. Take a different algebraic conjugate if $\beta$ is algebraic, or another transcendental number otherwise, and compare the minors. The pair of maps is injective, so $h\le2b$.

The closed forms $\omega_i=d\log y_i-\beta\,d\log x_i$ are killed by $\partial$ because $\partial y_i/y_i=\beta\,\partial x_i/x_i$. Every $L$-linear relation among them is generated by constant relations. To see this, write a form as $\sum_j h_j\theta_j$ in a maximal independent sublist. Exterior differentiation gives $\sum_j dh_j\wedge\theta_j=0$. Contracting with $\partial$ gives $\sum_j (\partial h_j)\theta_j=0$ after extension to $\mathcal F$. Independence survives extension of scalars, so each $h_j$ is constant. This is the closed-form argument used in differential algebra (compare~\cite{Ax71}). The constant relations on the $\omega_i$ form $(B^\perp)_\C$. Consequently
\[
        D=\dim_L\Omega^1_{L/\C}\ge b+1 ,
\]
since the nonzero map $\partial$ kills a subspace of dimension $b$.

For $\eta=\sum_i a_i y_i\,d\log x_i$, equation~\eqref{stationary} gives $\sum_i a_i\,dy_i\wedge\omega_i=-\beta\,d\eta=0$. Thus closedness of $\eta$ alone would suffice here. Contract once more. Since the relations on the $\omega_i$ after extension to $\mathcal F$ are generated by constant relations, $\sum_i a_i(\partial y_i)\omega_i=0$ makes $(a_i\partial y_i)_i$ orthogonal to $B$. Hence $\partial(\sum_i v_i a_i y_i)=0$ for each $v\in B$, so $\sum_i v_i a_i y_i\in\C$. Its universal differential gives
\begin{equation}\label{pairing}
              \sum_i v_i a_i y_i\,d\log y_i=0\qquad(v\in B).
\end{equation}
The dual of $\Omega^1_{L/\C}$ injects into $H\otimes_{\R}L$ by evaluating $d\log x_i,d\log y_i$, since the generators determine a derivation and constant products impose their relations. Equations~\eqref{pairing} impose $b$ independent conditions on the second projection $V\otimes_{\R}L$. Indeed their restriction to a real basis of $B\subset V$ gives a Gram matrix with positive weights $a_i y_i$ at every sufficiently small positive parameter. Its determinant is a nonzero germ. Thus $b+1\le D\le h-b\le b$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{simultaneous}]
Normalize by $c=0$ and $I=1$. Each labelled distance tuple determines at most two shapes. Indeed the squared distances determine the Gram matrix of the vectors based at $q_1$ by polarization, hence one orbit under the full orthogonal group and at most two under rotations. Thus an infinite fibre of shapes is equivalent to an infinite fibre of normalized distance tuples.

Fix an irrational $\rho>2$ and any positive masses. If there are infinitely many distance tuples, some coordinate projection is infinite and contains an interval by o-minimality. Definable choice lifts the points of a subinterval to positions and a multiplier, giving a germ in which that distance varies. Use Lemma~\ref{irrclaim} with $\beta=2-\rho$, $x_{ij}=r_{ij}$, $y_{ij}=r_{ij}^{2-\rho}$ and $a_{ij}=m_i m_j$. In the larger field containing the positions and the multiplier, the identities $r_{ij}^2=(q_i-q_j)\cdot(q_i-q_j)$ and \eqref{real} give
\begin{align*}
 \sum_{i<j}m_i m_j y_{ij}\,d\log x_{ij}
 &=\sum_{i<j}m_i m_j\frac{y_{ij}}{r_{ij}^2}
               (q_i-q_j)\cdot(dq_i-dq_j)\\
 &=\lambda\sum_i m_i q_i\cdot dq_i=\tfrac{\lambda}{2}\,dI=0 .
\end{align*}
Universal differentials inject after field extension in characteristic zero, by extending a transcendence basis. Thus \eqref{stationary} holds over $L$ itself. Only the polynomial distance equation was differentiated universally. The irrational power rule was used for $\partial$ alone. The contradiction proves finiteness for every positive mass vector when $\rho$ is irrational.

\noindent\textit{The finite set of exponents.} As $(m,\rho)$ varies, the family of normalized distance tuples is definable, since positive real powers can be expressed using $\exp$ and $\log$. Its parameter set of infinite fibres is definable by cell decomposition. Denote the projection of that parameter set to the exponent axis by $E_N$. The preceding argument gives $E_N\subset\Q$. A definable subset of the line is a finite union of points and intervals, so $E_N$ is finite.

\noindent\textit{The algebraic exceptional sets.} Only now, for each $\rho\in E_N$, use the full algebraic system \eqref{metric}--\eqref{forces} on $Z_{12}=1$. Let $\mathcal T_\rho$ be the mass locus of positive-dimensional geometric fibres of this system. It contains every positive mass with infinitely many physical shapes at this exponent. The projection to affine mass space over $\Q$ is of finite presentation, using finitely many equations and inverses for denominators. Fibre dimensions are bounded by the number of variables. Each dimension stratum is locally constructible and hence constructible on this affine base, so $\mathcal T_\rho$ is constructible. Fibre dimension is preserved by base change. See \cite[Tags~05F9, 054C and 05F8]{Stacks}.

Let $B_\rho$ be the closure of this locus after base change to $\C$. It is defined over $\Q$. Indeed, decompose the constructible locus over $\Q$ into finitely many nonempty principal opens of integral closed subsets. For an open defined by $f\ne0$ in a domain, multiplication by $f$ remains injective after tensoring with $\C$ over $\Q$. Hence the open remains dense in the entire base change of its closure. Taking the finite union proves the assertion. The ambient finite-module argument of Section~\ref{special} makes each $B_\rho$ proper.

Permuting labels or rescaling all masses by a common nonzero factor preserves the infinite algebraic fibre locus over $\C$. For rescaling, use
\[
 (m,z,w,D)\longmapsto
 (u^{2(p+q)}m,u^qz,u^qw,u^{-2p}D)
\]
with $u\in\C^\times$. The transformation preserves both equations and every nonzero scalar occurs as $u^{2(p+q)}$. After either operation one returns to the slice by rotation. Thus $B=\bigcup_{\rho\in E_N}B_\rho$ is a proper permutation-invariant closed cone defined over $\Q$.

No irreducible complex hypersurface satisfying \eqref{binarytest} lies in $B$. Otherwise it would lie in one $B_\rho$ and, by codimension one and properness, be an irreducible component of it. Away from the other components the constructible locus of positive-dimensional fibres is dense on this component. It must meet the relative open set of finite fibres given by Theorem~\ref{surface}, a contradiction.

If $B$ is empty take $P_N=1$. Otherwise take nonzero homogeneous rational generators $g_j$ for its vanishing ideal, and an integer $D_0\ge\max\deg g_j$. Use the polynomial
\[
 P_N(m)=\sum_{\sigma\in S_N}\sum_j
    \left(\sum_i m_i^2\right)^{D_0-\deg g_j}g_j(\sigma m)^2 .
\]
This nonzero symmetric polynomial is homogeneous of degree $2D_0$. For real $m\ne0$ the powers of $\sum_i m_i^2$ are positive. As $B$ is permutation invariant, the sum of squares vanishes exactly on $B(\R)$, including the origin when $B$ is nonempty. This equality of zero sets is asserted only over the reals. In particular every infinite physical fibre lies over $P_N=0$.

A real irreducible hypersurface with a smooth positive point is absolutely irreducible. Otherwise its conjugate components would meet at every real point, making that point singular. Local real analytic coordinates at the smooth point give a positive open patch, Zariski dense by analytic continuation in the corresponding complex coordinates. Thus for any such homogeneous hypersurface satisfying \eqref{binarytest}, some positive point lies outside $B$ and $P_N$ is nonzero there. In particular, for $a,b>0$ the hyperplane $a m_2-b m_1=0$ has such a point. Scale it by $a/m_1$ to obtain $m_1=a,m_2=b$ while preserving nonvanishing by homogeneity. Permutation invariance gives the assertion for any two labels. For $N=2$ one may simply take $P_2=1$.

\noindent\textit{Finite fibres and the physical exceptional set.} Cell decomposition with parameters first bounds the number of points of every finite distance fibre by the total number of cells. Doubling this bound suffices for shapes, independently of whether $P_N$ vanishes. For each fixed $\rho\in E_N$, positive rational powers have semialgebraic graphs defined over $\Q$. Use the positive roots in the physical equations. Infinitude of the distance fibre is equivalent to some coordinate projection containing a nonempty interval, which is an ordered-field formula with rational coefficients. Quantifier elimination over real closed fields~\cite[Cor.~1.4.7 and Prop.~5.2.2]{BCR98} and the finite union over $\rho\in E_N$ prove the semialgebraic assertion. This argument concerns the actual infinite physical fibres. The complex closures $B_\rho$ are used only to construct a sufficient condition for finiteness.
\end{proof}

The argument gives no explicit list of exceptional exponents, coefficients of $P_N$ or numerical bound for the sizes of finite fibres. In particular, it does not decide whether the Newtonian exponent belongs to $E_N$.

\section{Three prescribed masses}\label{three}

Fix a rational exponent and three positive masses $a,b,c$. We continue to write $\ell$ for the number of retained columns and use $\mu_d$ for the set of complex $d$th roots of unity.

\begin{theorem}\label{threefixed}
Let $N\ge3$ and $k=p/q>0$ be in lowest terms. Suppose that for every ordering $(a,b,c)$ of the three prescribed masses neither of the following resonances occurs for any of the indicated roots of unity.
\begin{align}
 \xi a^{-q/(q+2p)}+\eta b^{-q/(q+2p)}+
     \zeta c^{-q/(q+2p)}&=0,\qquad \xi,\eta,\zeta\in\mu_{q+2p},
     \label{resone}\\
 \left(\frac{ab}{\xi a+\eta b}\right)^{p+q}
       &=(-1)^q c^q(a+b)^p,\qquad \xi,\eta\in\mu_{p+q}.
       \label{restwo}
\end{align}
In \eqref{restwo} require also $\xi a+\eta b\ne0$ and $\xi a^2\ne\eta b^2$. Then the algebraic system \eqref{metric}--\eqref{forces} has finitely many rotation classes on a nonempty relative Zariski open set of the remaining masses. For the Newtonian exponent the two resonances reduce, up to permutation, to
\[
 c^{-1/2}=a^{-1/2}+b^{-1/2},
 \qquad c=\frac{(ab)^{3/2}}{(a+b)^2}\quad (a\ne b).
\]
\end{theorem}

In the Newtonian four-body degeneration diagrams of Albouy and Kaloshin~\cite[pp.~559--560, \S\S5.3--5.4, (16) and (20)]{AK12}, the substitution $(m_1,m_2,m_3)=(c,a,b)$ gives the first equality and $c^2(a+b)^4=a^3b^3$. The additional condition $a\ne b$ in the second branch comes from the nonzero spoke in the proof below. For general $N$ and $p/q$ we first show why a degeneration forces the three marked edges to occur together.

Take $K=\C$. Assume that the fibre over the algebraic closure of the rational function field in the remaining masses is infinite. On a curve in the slice choose any point with $F>0$. Apply Sections~\ref{primary} and~\ref{cutsection} to an arbitrary nonempty primary congruence class. Use the three prescribed labels as marks and form the prefix only from the others. The cut requires only that the newly appended mass be the sole possible nonunit on surviving edges. Thus all three stopping properties hold, with a free label again meaning an unmarked label outside the prefix.

\begin{proposition}\label{toptri}
At the stopping prefix the ordinary edges of $E$ are exactly the three marked edges. They have one common pair of exact depths. In particular all three marked $D_{ij}$ have order $-F$ at the primary point, and there is only one nonempty primary class.
\end{proposition}
\begin{proof}
Suppose there were no ordinary edge. The stopping rule leaves at most three spokes, all marked. Each occurring exact depth needs at least two spokes by \eqref{balanced}, so all spokes have the same pair of exact depths. In common scales write $X_i,Y_i$ for their nonzero leading coordinates. At each nonzero first site $x$ the child equation is $\sum_{X_i=x}m_i Y_i=0$. At each nonzero second site $y$ it is $\sum_{Y_i=y}m_i X_i=0$. Since every nonempty partial sum of the three masses is nonzero, a first site must use at least two distinct second sites and conversely. One occupied pair therefore forces at least two first sites, each with at least two occupied pairs. Three marks cannot fill four positions.

Write $s$ and $s+nC$ for the least and greatest primary first depths of ordinary edges in $E$. Number the levels by $0,\ldots,n$, allowing gaps. Use $t,r,\ell,h,v_*$ and the rows and retained columns of Sections~\ref{twolevels}--\ref{countsection} at the lower end. Interchanging the coordinates gives the count at the upper end. The first two levels in the exchanged count correspond to $n,n-1$ in the original order, since the ordinary second depth at level $j$ is $F-s-jC$.

\noindent\textit{The count without a common triangle.} Suppose no marked triangle occurs at one pair of exact depths. At any fixed exact first depth there is at most one ordinary edge with two marked endpoints. Two such edges would share a mark and have equal exact second depths by \eqref{full}. Their third side would have both depths at least as large. First \eqref{bounds} forces equality in the primary entries, placing this side in the chosen class. Then the refined upper bound gives equality in both exact depths, so the third side would be selected. The same holds at a fixed exact second depth.

Consequently Lemma~\ref{cost} applies to any collection of rows or columns whose relevant nodes have no spoke of $E$. Its proof uses one refined node at a time. Even with three marks in the entire row, the node has at most one edge with both endpoints marked. If a maximizing edge has a free endpoint, a tie in \eqref{newdepth} is possible only for two edges joining that endpoint to distinct marks. Their third edge in the same list gives the contradiction of Lemma~\ref{cost}. In particular every counted row contains a free label and uses at least three first residues, by the bound for a single row.

Every horizontal label has $A_i\ge s$. Otherwise its primary first-coordinate node at $s$ excludes the origin, and all its endpoints have first depth below $s$. All selected edges there would be horizontal with both endpoints marked by Lemma~\ref{geometry}. The sum of coefficients within a refined node would then require two marked edges at the same exact first depth. We may therefore use $X_i$ for each horizontal label. These residues are distinct within each row, since $B_{ij}\ge t+C$ forces $A_{ij}\le s$ regardless of the individual second depths.

\noindent\textit{The two outer boundaries.} A spoke at $s-C$ requires at least two such spokes by \eqref{shift}. Their endpoints are marked by the stopping rule and are neither horizontal nor in retained columns. Thus $h+v_*\le1$. If $\ell>0$, then $\ell\le r+v_*-2$ gives $r\ge2$. Even after omitting the row of the origin we have $r_0\ge r-1\ge1$ and $r-1\le\ell+h-1$. Adding the bounds requires $h+v_*\ge2$, a contradiction.

If $\ell=0$, all free horizontal labels have $X_i=0$. With at most one available mark no row can have the three distinct first residues required for a counted row. Only the omitted row could remain. It contains at most one free label, by distinctness, and at most one available mark. The sole possible horizontal edge contradicts $O_s=0$ in \eqref{shift}. Thus no spoke occurs at $s-C$. Exchanging the coordinates gives the same conclusion at the opposite boundary, excluding a spoke at primary first depth $s+nC$.

\noindent\textit{Equality in the counts.} All rows can now be counted. We distinguish two cases at the lower end.
\begin{enumerate}
\item If $\ell=0$, take any row. Its free labels have $X_i=0$, so at least two marks have $X_i\ne0$ and $A_i=s$. These marks meet only level zero. By Lemma~\ref{geometry} the only possible higher level for either would be $s+C$, placing the mark in a retained column.
\item If $\ell>0$, then
\[
 r\le q_X-2\le\ell+h-1,\qquad
 \ell\le q_Y-2\le r+v_*-2 .
\]
Addition forces $h+v_*=3$ and equality at every step. Thus each mark is either horizontal only or retained vertical only. Equality requires $q_X=\ell+1+h$. If a horizontal-only mark had $X_i=0$, the $\ell$ column values, the single value zero and at most $h-1$ other marks would give $q_X\le\ell+1+(h-1)=\ell+h$. Hence each horizontal-only mark has $X_i\ne0$, so $A_i=s$ and, as in the first case, it meets only level zero.

A retained vertical-only mark must have $B_i\ge t$. Otherwise its class for $B_{ij}\ge t$ is outside the class of the origin. Every retained vertical label in it is a mark, since a free one would be horizontal and in the rectangle. All differences needed from the class are internal. If a row value occurs among the second representatives of retained columns, translate the entire outside class to place one of its representatives at that value. This saves at least one of the $v_*$ additional values. If no row value occurs, the $r\ge1$ available row values already give slack. Both cases yield a representation with $q_Y\le r+v_*-1$, contradicting the column bound.
\end{enumerate}

\noindent\textit{The span of the ordinary levels.} Suppose $n\ge2$. If the first case holds at the lower end, at least two marks meet only level zero. At the upper end the first case would require two marks confined to level $n$, while the second would require every mark to meet level $n$ or $n-1$. Neither is possible. By symmetry the second case holds at both ends. No mark can then be confined to either extreme, so all three are retained vertical only in both counts. In the lower count $A_i<s+C$ precludes level two or higher. Since each mark must also meet level $n-1$, we obtain $n=2$. Retention in the upper count now gives $B_i<F-(s+2C)+C=t$, contradicting $B_i\ge t$.

For $n=1$ every free label occurs at both levels by the stopping rule. Count also the column containing the origin, if present. At first depth $s+C$ the upper boundary argument has already excluded every selected spoke, so the column bound applies there. Every horizontal endpoint has $A_i\ge s$, and each row contains a free label, giving $B_i\ge t$ throughout the row. The exchanged argument puts every vertical endpoint in the rectangle as well. Write $\ell'$ for the number of all columns and $h',v'$ for the numbers of marks occurring on only the horizontal or only the vertical level, respectively. All free labels are represented on both sides, so a zero first residue of a free label is already a column value. No extra place for zero is needed. Consequently
\[
 r\le\ell'+h'-2,\qquad \ell'\le r+v'-2 .
\]
These inequalities require $h'+v'\ge4$, impossible with three marks.

For $n=0$ there is no free label. Both possible spoke levels for the horizontal equations have been excluded. Each occupied exact first depth then requires at least two marked edges. This contradiction proves the existence of the triangle at a common pair of exact depths.

\noindent\textit{Locating the triangle.} Let the triangle have first primary depth $s+jC$ and suppose $j\ge1$. No spoke occurs at $s-C$, since such a spoke would be marked and could meet only level zero. Every row contributes the usual relation by Lemma~\ref{cost}, since no horizontal edge can have two marked endpoints.

If $j\ge2$, the single-edge estimate in Lemma~\ref{geometry} at a triangle edge gives $A_i\ge s+(j-1)C\ge s+C$ for each mark. The same lower bound $s+C$ holds when $j=1$ and the triangle column contains the origin. In either case no mark lies in a retained column or supplies a nonzero first residue to a row. Thus $q_X\le\ell+1$ and $r\le\ell-1$, so $\ell\ge2$. The retained columns have only free horizontal labels. Their bound gives $\ell\le r-2$, a contradiction.

If $j=1$ and the triangle column is retained, all three marks lie in that one column. They supply no first value beyond those already allowed for the columns. Again $r\le\ell-1$, hence $\ell\ge2$. Omit just the triangle column. The remaining $\ell-1$ columns form a nonempty collection of free horizontal labels, giving $\ell-1\le r-2$, again impossible.

Thus $j=0$. Interchanging coordinates gives $n-j=0$, whence $n=0$. The stopping rule leaves no free labels, so the three marked edges form the entire ordinary part of $E$. Equation~\eqref{weights} gives $\ord_P D_{ij}=-F$ on all three. Every nonempty primary congruence class could have been chosen at the outset and would have to contain these same edges. The class is therefore unique.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{threefixed}]
If the generic fibre is infinite, take a pole of a varying $D_{ij}$ and apply Proposition~\ref{toptri}. At the triangle let $X_i,Y_i$ denote its first and second child coordinates, normalized at the two exact \emph{difference} depths, with translations allowed. They are pairwise distinct in each list. Absorb common scales into the leading values $D'_{ij}$ so that
\[
          (D'_{ij})^q\big((X_i-X_j)(Y_i-Y_j)\big)^p=1 .
\]
If there is no spoke, the two child equations give common nonzero cyclic values $L_X$ and $L_Y$ of $m_i m_j D'_{ij}/(X_i-X_j)$ and $m_i m_j D'_{ij}/(Y_i-Y_j)$, respectively, in the order $12,23,31$. Thus $Y_i-Y_j=(L_X/L_Y)(X_i-X_j)$. Substitution gives
\[
 (X_i-X_j)^{q+2p}=(m_i m_j)^q L_X^{-q}(L_Y/L_X)^p.
\]
Take one $(q+2p)$th root of the common factor. Each cyclic difference is this root times $(m_i m_j)^{q/(q+2p)}$ times a $(q+2p)$th root of unity. Summing the differences and dividing by the common root and $(abc)^{q/(q+2p)}$ gives \eqref{resone}.

If spokes occur, their primary first depths must be $s$ or $s-C$ by incidence with the triangle and the congruence condition. Either depth would need at least two marks by \eqref{shift}, so only one type occurs. Exchange the coordinates if necessary to put all spokes at $s$. All three individual second coordinates have the same nonzero primary leading term $Y_*$ at depth $t$, since one endpoint has a spoke and all mutual second depths equal $t+C$. This term precedes the three distinct child coordinates $Y_i$ of the triangle.

The selected spokes therefore have equal exact second depths, and \eqref{full} gives equal exact first depths. Their common first depth must equal that of the triangle. A larger depth would force the difference of two spoke endpoints to have too large a depth. A smaller depth would give all spoke endpoints the same leading coordinates in both columns, so their coefficient sum would be a nonzero multiple of a positive partial sum of the masses.

Use the origin as base for the first coordinates. Each nonzero first site of the triangle gives a selected spoke, since its two individual depths then equal those of a selected spoke, with unit mass and the same primary class. If all three sites were nonzero, the child equation at the origin would give $(a+b+c)Y_*=0$. Thus exactly two sites are nonzero. The spoke sum in \eqref{shift} gives $aX_1+bX_2=0$ after relabelling. Rescale to obtain $(X_1,X_2,X_3)=(b,-a,0)$ and absorb the common scale in the $D'_{ij}$.

Put $v=(Y_1-Y_3)/(Y_1-Y_2)$, so $v\ne0,1$. The second column has no spoke at the triangle depth. Its child equations at $Y_1,Y_2$ give
\[
 \frac{D'_{13}}{D'_{12}}=-\frac{bv}{c},\qquad
 \frac{D'_{23}}{D'_{12}}=-\frac{a(1-v)}{c}.
\]
The two products of differences relative to that on $12$ are $bv/(a+b)$ and $a(1-v)/(a+b)$. Taking the corresponding metric ratios gives
\[
 (bv)^{p+q}=(a(1-v))^{p+q}=(-1)^q c^q(a+b)^p .
\]
Write $bv=\xi R$, $a(1-v)=\eta R$ with a common nonzero root $R$ and $\xi,\eta\in\mu_{p+q}$. Since $v+(1-v)=1$, we have $R(\xi a+\eta b)=ab$. In particular the denominator is nonzero and $R=ab/(\xi a+\eta b)$ gives \eqref{restwo}. The ordinary part of the first child equation at $X_1=b$ is, up to a common nonzero scale,
\[
 \frac{abD'_{12}}{a+b}+\frac{acD'_{13}}b
        =aD'_{12}\left(\frac b{a+b}-v\right).
\]
It must cancel a nonzero spoke. Hence $v=\xi a/(\xi a+\eta b)\ne b/(a+b)$, equivalently $\xi a^2\ne\eta b^2$.

For $p=1,q=2$, three fourth roots of unity with positive weights can sum to zero only on a common line through the origin. This gives the first Newtonian equality after a permutation. In \eqref{restwo}, $(\xi a+\eta b)^3$ must be positive real. Two distinct cube roots would put the sum strictly inside the sector between consecutive cube roots, so $\xi=\eta$. The second equality follows, and the inequality becomes $a\ne b$. Conversely the real signs for the first equality and $\xi=\eta=1$ for the second give the corresponding resonances.

An infinite generic fibre would thus produce a resonance in some ordering. When they are all excluded, localization as in Section~\ref{special} gives the stated relative open set.
\end{proof}

\noindent\textit{Boundary cases.} For $\rho=3$ and $(a,b,c)=(1,1,1/4)$ both numerical equalities hold. The restriction $a\ne b$ excludes the second branch in that ordering, while the first branch still applies. For three equal prescribed masses, the second resonance would give $|\xi+\eta|^{2(p+q)}=2^{-2p}$. The left side is an algebraic integer and the right side is a nonintegral rational number. The first resonance holds exactly when $3\mid(q+2p)$, since three unit complex numbers sum to zero precisely when equally spaced. Equal masses therefore avoid both resonances at $\rho=3$ and meet the first at $\rho=4$.

A resonance by itself does not imply an infinite physical fibre. For instance, for $N=3$ and any positive masses, a noncollinear physical configuration has $\lambda/(\sum_i m_i)=r_{ij}^{-\rho}$ for every pair, by comparing the coefficients of the two independent differences at each vertex in \eqref{real}. It is equilateral. On a line fix the order, centre and multiplier one. The function $I/2+U$ is strictly convex on that order chamber in the centred subspace, since the quadratic term is positive definite and each inverse power of a positive separation is convex. Equation~\eqref{real} makes every such configuration a critical point, so there is at most one per order. The physical fibre is finite even in the equal-mass example at $\rho=4$. This check gives no general conclusion about the algebraic fibres in resonant cases.

\section{An arithmetic test on the masses}\label{arith}

A valuation of the coefficient field can sometimes be obtained from a prime. For comparison, the Newtonian criterion of Liu and Liu~\cite[Prop.~3, (9)]{LL26} assumes nonzero masses and total mass, with two masses and their sum units and the remaining masses taking successive standard basis values in lexicographic order. The criterion below prescribes a separate first nonzero coordinate for every mass. It allows arbitrary residue characteristic and requires a condition on $k=p/q$ and $N$.

\begin{proposition}\label{hierarchy}
Suppose the nonzero masses in a field of characteristic zero admit a valuation into a lexicographically ordered rational vector space with $N$ slots. After reordering the labels, the first nonzero slot of the value of $m_i$ is the $i$th and is positive. Suppose at least one of the following three conditions holds.
\begin{equation}\label{arithrange}
 q>1,\qquad 2k\ge N,\qquad
 k(k+1)(N-k-2)>\binom N2 .
\end{equation}
Then the algebraic system \eqref{metric}--\eqref{forces} has finitely many rotation classes over the algebraic closure of the mass field. The residue characteristic is unrestricted.
\end{proposition}

\begin{proof}
Otherwise take a curve as in Section~\ref{primary}. Use any point of the complete curve with $F>0$. Such a point exists since some $D_{ij}$ varies. Refine the primary order by the given valuation of the coefficient field, extended to its algebraic closure. Here we maximize the negative weight value for the composite valuation over the \emph{entire graph}, with no restriction to a primary congruence class. Write $E$ for the maximizing set. Equations~\eqref{full} and~\eqref{balanced} hold by Lemma~\ref{site}. Their depth inequalities are now global. The $d_i$ are rationally independent, since the earliest nonzero coefficient in a relation survives in its own coordinate. The vector $\Fhat$ has positive primary entry.

Form the bipartite multigraph with first and second exact depths as its two vertex sets. Keep distinct edges even if both endpoints agree. A simple cycle may have length two, consisting of two parallel edges. A bridge would be the sole edge of a cut, contrary to \eqref{balanced}. Thus every edge belongs to a simple cycle. Give the edges of one such cycle alternating signs $+1,-1$. These signs form an integer circulation with all edges oriented from the first side to the second. Once the cycle is chosen, the calculation uses integers independently of the residue characteristic.

Write $\sigma_i$ for the sign of $io$ if on the cycle, zero otherwise, and $n_i$ for the sum of signs on ordinary cycle edges incident to label $i$. The total sign is zero. Summing \eqref{full} with these signs cancels each vertex depth and gives
\[
 0=-(1+k)\Fhat\sum_i\sigma_i+\sum_i(n_i-k\sigma_i)d_i.
\]
The primary entry gives $\sum_i\sigma_i=0$. Independence of the $d_i$ now yields
\begin{equation}\label{arithcycle}
                         q n_i=p\sigma_i\quad\text{for all }i.
\end{equation}

We first exclude a cycle of ordinary edges alone. Let $i$ be its earliest label. Project the exact depths onto the primary slot and the mass slots through $i$. Write $G$ for the projection of $\Fhat$ and $d>0$ for that of $d_i$. The other mass values on the cycle project to zero. Use potentials $a$ and $\Fhat-b$ on the two sides of the graph. After projection the jumps from first to second, taken as first minus second, are $d$ on edges through $i$ and zero elsewhere. If $L(x)$ is the sum of signs of the edges through $i$ at first potential $x$, the two balances give $L(x)=L(x+d)$. Finite support and $d>0$ force $L=0$. Two edges $ij,ih$ counted at the same $x$ would have equal projected second depth $G+d-x$. The third side $jh$ would have projected sum at least $G+d$, exceeding its bound $G$. This contradiction excludes an ordinary cycle. All bounds here are global since the full valuation was maximized over all edges. Every cycle must therefore contain a spoke. Its sign is $\pm1$, which is impossible in \eqref{arithcycle} for $q>1$ since $(p,q)=1$.

\noindent\textit{Counting earlier neighbours.} Now $k$ is a positive integer. Fix a simple cycle and a spoke $io$ on it. Subtract $a_i$ from all its vertex potentials. Every resulting potential is an integral combination of $\Chat=(1+k)\Fhat$ and the $d_j$, by following a path from the first end of $io$. The coefficients are unique. Call the coefficient of $d_i$ the height. The ends of $io$ have heights $0,k$. Edges missing $i$ have no height change, and ordinary edges through $i$ have unit change.

For a later label $j>i$ we have $d_j<d_i$. On a selected $ij$ the corner rule \eqref{corner} holds. Indeed if $a_{ij}<a_i$ then $b_{ij}>b_i$, so $a_j+b_j<a_i+b_i$. If both depths are larger, $a_j+b_j=a_i+b_i$. Both alternatives violate
\[
             a_j+b_j\ge-k(\Fhat+d_j)>-k(\Fhat+d_i).
\]
Interchange the columns for the remaining case. Thus such an edge has heights $(0,-1)$ or $(k+1,k)$. In the path complementary to $io$, each gap between consecutive integers $r,r+1$ for $0\le r<k$ must be crossed. Neither height pair for a later neighbour crosses such a gap. Each crossing requires an ordinary edge through $i$ and changes the height by one. Choose a crossing for each gap. They are distinct edges and hence involve $k$ distinct earlier labels $j<i$, since each unordered pair gives only one ordinary edge. On them
\begin{equation}\label{neither}
                      a_{ij}\ne a_i,\qquad b_{ij}\ne b_i .
\end{equation}
Indeed equality in either column would give the same two height alternatives as for a later label.

\noindent\textit{Two separated spokes.} Some two spokes on the cycle have no common depth vertex. Indeed there are at least two spokes since their signs sum to zero. Four or more suffice since each edge in a simple cycle meets at most two other cycle edges. Two parallel spokes alone would violate \eqref{arithcycle}. If there are exactly two spokes and they meet, deleting them leaves a path of ordinary edges. Consecutive edges of this path share a depth and have primary depth sum $F$, so the entire path has the same pair of primary depths.

The earliest label on this cycle cannot carry a spoke, since each spoke requires $k$ earlier neighbours on the cycle. Project through this earliest label as before, now taking potential classes modulo $(1+k)G\Z$. The spokes have zero jump in the quotient, and the projected $d$ has infinite order since its primary entry is zero and $G$ has positive primary entry. Again $L(x)=L(x+d)$ and $L=0$. All first depths on the ordinary path have the same primary entry, so equality modulo $(1+k)G\Z$ implies equality of the projected depths themselves. The third-side contradiction excludes this case too.

Take two such separated spokes $io,ho$. Both exact first depths and both exact second depths are distinct. Hence
\[
 x=a_{ih}=\min(a_i,a_h),\qquad y=b_{ih}=\min(b_i,b_h).
\]
The primary entry of $x+y$ is at most $-kF$. Call a pair \emph{far} if $A_{ij}+B_{ij}\le-kF$. In particular $ih$ is far and cannot be a chosen ordinary edge. The two sets of $k$ earlier neighbours of $i,h$ have at most one label in common. Indeed each common $j$ has
\[
 a_{ij},a_{hj}\ge x,\qquad b_{ij},b_{hj}\ge y .
\]
For instance, $a_{ij}<x$ would give $a_{hj}=a_{ij}$ and both second depths strictly above $y$ by \eqref{full}, impossible for the second difference of $i,h$. At least one first depth must equal $x$ and at least one second depth must equal $y$. The equalities occur on opposite edges since each selected ordinary edge has primary sum $F$. Only one orientation is possible by \eqref{neither}. For instance $a_{ij}=x$ requires $x=a_h$, ruling out $a_{hj'}=x$ for any common neighbour $j'$. If $a_{ij}=x$ and $b_{hj}=y$ for two common neighbours $j,j'$, the ultrametric inequality through $h$ in the first coordinate and through $i$ in the second gives
\[
 A_{jj'}+B_{jj'}\ge (F-y_0)+(F-x_0)>F ,
\]
where the subscript $0$ denotes the primary entry. This contradicts \eqref{bounds}. Counting the centres and the union of the two sets of neighbours gives $N\ge2+2k-1=2k+1$, excluding $2k\ge N$.

\noindent\textit{A matching of far pairs.} For the last test suppose $2k<N$. At the primary level every first depth on our cycle is congruent modulo $C=(1+k)F$. Each chosen neighbour $j$ of $i$ satisfies
\[
             (A_{ij}-A_i,B_{ij}-B_i)=(0,C)
                           \quad\text{or}\quad (C,0).
\]
Indeed neither increment can be negative, by $A_j+B_j\ge-kF$ as in the corner argument. They sum to $C$, and the first is a multiple of $C$ because each step in the primary potentials changes them by $0$ or $\pm C$. Scale the two coordinates at depths $A_i,B_i$, using powers of the primary parameter with exponents $A_i/k,B_i/k$. In this frame $i$ has two nonzero residues. Each of its $k$ chosen neighbours shares exactly one residue with $i$. Among neighbours sharing the first residue, the first differences have depth at least $A_i+C$ by comparison through $i$. If two also had the same second residue, their mutual depth sum would exceed $A_i+C+B_i=F$. Hence their second residues are distinct. The same applies with coordinates reversed.

If $A_i<A_h$, then $B_h<B_i$. Among $i$ and its neighbours at most one label has zero first residue in the frame of $i$. Likewise at most one among $h$ and its neighbours has zero second residue in the frame of $h$. Retain $k$ labels on each side with the indicated nonzero residues. A label on the first side has individual depths $A_i$ and at least $B_i$, and one on the second side has depths at least $A_h$ and $B_h$. Thus the lists are disjoint and every cross pair has depths $(A_i,B_h)$, hence is far. Pair them in any order. The case $A_h<A_i$ is symmetric.

If $A_i=A_h$, then $B_i=B_h$ and a common frame is available. The centres differ in both residues since $ih$ is far. Write their residue pairs as $(X_i,Y_i)$ and $(X_h,Y_h)$. From \emph{both} lists of $k+1$ labels remove the labels in the two cross positions $(X_i,Y_h)$ and $(X_h,Y_i)$. At most two labels are removed from each list. The remaining lists are disjoint, since a common label would have to share one coordinate with each centre.

Across the lists, join any two labels differing in both residues. They form a far pair. Each centre is joined to the whole other list. A neighbour retaining the first coordinate of its centre can fail to be joined only to a neighbour retaining the first coordinate of the opposite centre and having the same second residue. There is at most one such neighbour by distinctness. The same argument applies with the coordinates reversed and from either side. Thus each singleton has a neighbour, and every subset of at least two labels sees the entire opposite list. Hall's condition holds, so a matching saturates the smaller list.

If the smaller size is $k-1$, exactly two labels were removed from that side, one at each cross position. They differ in both coordinates, so they form a further far pair. Neither could occur in the matching, since both positions were excluded on the opposite side as well. This gives $k$ disjoint far pairs in all cases.

\noindent\textit{An interval estimate.} Write $s_{ij}=A_{ij}+B_{ij}$. On any $m\ge3$ remaining labels take a far pair $i,h$ and put $S=s_{ih}$, $D=F-S$. Then
\begin{equation}\label{intervalbound}
 (F-S)+\sum_{j\ne i,h}(2F-s_{ij}-s_{hj})\ \ge\ (m-3)D.
\end{equation}
To prove this, put $X=A_{ih}$ and $Y=B_{ih}$. The excess $s_{ij}+s_{hj}-(F+S)$ can be positive only if $j$ is closer to one end in the first column and to the other in the second. Indeed otherwise one pair has sum at most $S$. In one orientation write
\[
 A_{ij}=X+u_j,\quad B_{hj}=Y+v_j,\qquad
 A_{hj}=X,\quad B_{ij}=Y,\qquad 0<u_j,v_j\le D .
\]
For this orientation the positive excess equals $u_j+v_j-D$, the length of $(D-v_j,u_j)\subset(0,D)$. The intervals for distinct labels are disjoint, since an overlap would give
\[
 s_{jj'}\ge S+\min(u_j,u_{j'})+\min(v_j,v_{j'})>F .
\]
Thus the sum of positive excesses is at most $D$ per orientation. The left side of \eqref{intervalbound} is $D+(m-2)D$ minus the sum of all excesses, hence at least $(m-3)D$.

Remove the $k$ matched pairs successively. At step $\nu=0,\ldots,k-1$ there are $m=N-2\nu\ge3$ labels left since $2k<N$. Apply \eqref{intervalbound} before removing the next pair. It counts exactly the terms $F-s_{ij}$ incident to that pair among the remaining labels, so none is counted twice. Each removed pair has $D\ge(k+1)F$ and every uncounted term is nonnegative. Thus at each point with $F>0$,
\[
 \sum_{i<j}(F-s_{ij})\ge
 (k+1)F\sum_{\nu=0}^{k-1}(N-2\nu-3)
 =k(k+1)(N-k-2)F .
\]
The strict last inequality in \eqref{arithrange} implies $\sum_{i<j}s_{ij}<0$. At a point with $F\le0$, every $s_{ij}\le0$ by \eqref{bounds}. Now $s_{ij}$ is $k$ times the order of $Z_{ij}Y_{ij}$. The nonzero function $\prod_{i<j}Z_{ij}Y_{ij}$ would have a divisor of negative degree on the complete curve, since some $F$ is positive. This contradicts degree zero. Equality in the numerical test would give no such strict conclusion.
\end{proof}

\begin{corollary}\label{prime}
Let $R\in\Z[m_1,\ldots,m_N]$ be primitive, homogeneous and irreducible over $\Q$. Suppose for some $i$ that $R|_{m_i=0}$ is nonzero and all its coefficients are divisible by a common prime $\ell$. Under \eqref{arithrange}, the algebraic system has finitely many rotation classes on a nonempty relative Zariski open set of $R=0$, dense in every complex component.
\end{corollary}
\begin{proof}
Relabel so $i=1$. The hypotheses and primitivity imply that $R$ involves $m_1$, so $m_2,\ldots,m_N$ are independent at the generic point. Use the $\ell$-adic Gauss valuation on $\Q(m_2,\ldots,m_N)$, with independent residues over $\mathbb F_\ell$. As a polynomial in $m_1$, $R$ has a unit coefficient by primitivity. Its nonzero constant coefficient has positive value, so the nonzero reduction has a root at zero. The linear-factor argument of Section~\ref{special} lifts this root to one of positive value. The lifted root is nonzero because the original constant coefficient is nonzero. Gauss's lemma and irreducibility identify this choice with an embedding of the function field of the hypersurface.

Refine the residue field successively by the orders in the independent residues of $m_2,\ldots,m_N$, extending the valuations at each step. One can carry out the construction on an algebraic closure, using compatible powers of $\ell$ at the first step and of the independent residue variables at subsequent steps. The first value group is contained in $\Q$ after normalizing $\ell$ to value one. The later orders supply the remaining $N-1$ rational coordinates. The composite valuation satisfies Proposition~\ref{hierarchy}. Its conclusion and the finite-module argument of Section~\ref{special} over $\Q[m]/(R)$ give a principal open set. Multiplication by its defining nonzero element stays injective after tensoring with $\C$ over $\Q$. The element thus avoids every minimal prime, so the open set is dense in each complex component.
\end{proof}

For $N=4$ and a prime $\ell$, the primitive polynomial $m_1m_2-\ell m_3m_4$ is irreducible by viewing it as a primitive linear polynomial in $m_1$. Its restriction to $m_1=0$ satisfies the divisibility test. Hence the corollary applies under \eqref{arithrange}, although each two-variable restriction is zero or a monomial and none satisfies \eqref{binarytest}. For $k=3$ the last test is $12(N-5)>\binom N2$, which holds for integral $N$ exactly when $7\le N\le18$. The valuation hypothesis on individual masses is essential to this argument. It cannot separate equal masses.

\section*{Acknowledgements}
\begin{sloppypar}
The first named author is partially supported by the National Key Research and Development Program of China (NKPs) [Grant Number 2024YFA1013201], the Natural Science Foundation of Chongqing (NSFCQ) [Grant Number \mbox{CSTB2024NSCQ-LZX0040}], and the Special Project of Chongqing Municipal Science and Technology Bureau [Grant Number 2025CCZ015].

\par\bigskip
\noindent\textbf{Declaration of AI use}\par\nobreak\smallskip

This manuscript was prepared and revised with the assistance of OpenAI's Codex, including help with proof analysis, mathematical exposition, notation, reference checking, and typesetting. The authors take full responsibility for the content.
\end{sloppypar}

\urlstyle{same}

\end{document}